\documentclass[12pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=16.4cm,textheight=22.5cm,centering]{geometry}
\usepackage{amsmath,amsfonts,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,booktabs,graphicx,tikz,xcolor,xurl,cite}
\usetikzlibrary{arrows.meta,calc,patterns,positioning}
\definecolor{phaseblue}{RGB}{37,80,119}
\definecolor{phasegreen}{RGB}{29,112,98}
\definecolor{phasegray}{RGB}{104,110,118}
\definecolor{renorm}{HTML}{19665F}
\definecolor{transverse}{HTML}{385B87}
\definecolor{softgray}{HTML}{818181}
\tikzset{>={Latex[length=2mm]}, every picture/.style={line cap=round,line join=round},
  figaxis/.style={draw=softgray!65,thin}, figlabel/.style={font=\small,align=center},
  figsmall/.style={font=\footnotesize,align=center}}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Cyc}{\operatorname{Cyc}}
\newcommand{\msin}{m_{\mathrm{sin}}}

\allowdisplaybreaks[2]
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.3em,itemsep=.25em}
\title[A power lower bound for sine sums]{A Power Lower Bound for the Bourgain--Konyagin Sine-Sum Problem}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, China}
\email{hxypqr@gmail.com}
\date{November 30, 2026}
\subjclass[2020]{Primary 42A05; Secondary 11B30, 60C05}
\keywords{Sine sums, Bourgain--Konyagin sine-sum problem, Bohr's problem, signed convolution, additive relations, finite Taylor recovery}
\begin{document}
\begin{abstract}
For every set $A$ of $N$ distinct positive integers, we establish the bound
\[
\max_{t\in\mathbb R/\mathbb Z}\left|\sum_{a\in A}\sin(2\pi at)\right|
\gg \frac{N^{4/7}}{(\log(2N))^{9/7}}.
\]
This gives a fixed power improvement over the square-root lower bound in the Bourgain--Konyagin sine-sum problem, answering the fixed-power question recorded in the comments to Problem~81 of Ben Green's collection of open problems. The proof combines local counting estimates, structural control of signed representation fibers, signed convolution, and finite Taylor recovery of positive mass from cancellation data. The optimal exponent remains open.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sine:sec:introduction}

Let \(\T=\R/\Z\), and let \(A\) be a nonempty finite set of positive
integers. We define its \emph{maximum sine sum} by
\begin{equation}\label{sine:eq:maximum-sine}
 M(A)=\max_{t\in\T}|S_A(t)|,
 \qquad S_A(t)=\sum_{a\in A}\sin(2\pi at).
\end{equation}
Our object is the nested extremal quantity
\begin{equation}\label{sine:eq:minimax}
 \msin(N)\coloneqq
 \inf_{\substack{a_1,\ldots,a_N\in\N\\a_1<\cdots<a_N}}
       \ \max_{t\in\T}
       \left|\sum_{j=1}^N\sin(2\pi a_jt)\right|
 =\inf_{\substack{A\subset\N\\|A|=N}}M(A).
\end{equation}
Thus the frequencies are fixed first, and the phase \(t\) may then depend on the whole frequency set.
We refer to the problem of determining the order of \(\msin(N)\) as the
\emph{Bourgain--Konyagin sine-sum problem}, in recognition of the upper
and lower bounds of Bourgain and Konyagin discussed below. The original
question is attributed to Harald Bohr.

Orthogonality gives
\[
 \int_\T S_A(t)^2\,dt=\frac N2,
 \qquad\hbox{and hence}\qquad \msin(N)\ge\sqrt{N/2}.
\]
Although the sine waves may exhibit substantial cancellation at individual
phases, the natural question is whether such cancellation can remain effective
at every phase. More precisely, do there exist absolute constants
\(\delta>0\) and \(c_\delta>0\) such that
\[
\msin(N)\ge c_\delta N^{1/2+\delta}
\]
for every positive integer \(N\), uniformly over all sets \(A\)
of \(N\) distinct positive integer frequencies?

The historical background begins with Harald Bohr's 1951 paper on the
uniform convergence of Dirichlet series and its connection with ordinary
polynomials \cite{Bohr1951}. In 1983, Bourgain used a
probabilistic construction to produce sets of positive integer frequencies satisfying
\begin{equation}\label{sine:eq:bourgain-upper}
 \msin(N)\ll N^{2/3}.
\end{equation}
He also investigated the limitations of the random-selection method.
His Theorem~2 establishes that, for independent Bernoulli random variables
\(\xi_k\) with \(\E\xi_k\le 1-\varepsilon\),
\[
 \left(\E\left\|\sum_k\xi_k\sin(2\pi kt)\right\|_\infty^2\right)^{1/2}
 \ge c_\varepsilon\left(\sum_k\E\xi_k\right)^{2/3}.
\]
Thus the exponent \(2/3\) is a natural barrier for independent random selection,
although this does not exclude better deterministic constructions.

In unpublished notes, the author has explored several variants of Bourgain's
probabilistic construction, including modifications involving additional greedy selection
procedures. None of these attempts has so far yielded an improvement over the exponent \(2/3\). This has led
the author to believe that \(2/3\) may indeed be the optimal exponent for the general Bourgain--Konyagin sine-sum
problem, in the sense that
\[
 \msin(N)\gg_\varepsilon N^{2/3-\varepsilon}
\]
for every \(\varepsilon>0\).

On the lower-bound side, the question of improving the elementary
estimate \(\msin(N)\ge\sqrt{N/2}\) has a long history.
In Problem~54 of his 1994 book \cite{Montgomery1994}, Montgomery recorded
the original sine-sum question and attributed it to Bohr.

In 1997, Konyagin \cite{Konyagin1997} established the lower bound
\begin{equation}\label{sine:eq:konyagin}
 \msin(N)\gg
 \left(\frac{N\log N}{\log\log N}\right)^{1/2}.
\end{equation}
This improves the elementary square-root bound by a factor tending to
infinity, but does not yield a fixed positive power improvement in \(N\).

The corresponding lower-bound question was subsequently recorded by Green
\cite{GreenProblems} in the comments to Problem~81 of his collection
\emph{100 Open Problems}. While Problem~81 itself concerns Chowla's
cosine problem, Green discusses the corresponding question for sine sums:
whether there exists an absolute constant \(\delta>0\) such that
\[
 \msin(N)\gg N^{1/2+\delta}
\]
uniformly over all sets of \(N\) distinct positive integer frequencies.

\subsection*{The companion cosine problem}
For comparison, write
\[
 K(A)=-\min_{t\in\T}\sum_{a\in A}\cos(2\pi at),
 \qquad \mathcal K(N)=\inf_{\substack{A\subset\N\\|A|=N}}K(A).
\]
Chowla's 1965 conjecture predicted that $\mathcal K(N)\gg\sqrt N$
\cite{Chowla1965}. In contrast to the Bourgain--Konyagin sine-sum problem, orthogonality by
itself does not give the conjectured one-sided bound: the cosine sum
can have large positive peaks. After the earlier subpolynomial bounds,
a breakthrough in 2025 was the establishment of polynomial lower
bounds, independently by Bedert \cite{Bedert2025} and by Jin,
Milojevi\'c, Tomon and Zhang \cite{JMTZ2025}. The latter obtained
$N^{1/10-o(1)}$ in their revised manuscript, while Bedert successively
improved his exponent from $1/12$ to $1/7-o(1)$ and then, in July 2026,
to $1/5-o(1)$. Shankar \cite{Shankar2026Fifth} removed the
subpolynomial loss at exponent $1/5$ in September 2026, and in November
obtained the uniform quarter-power bound
\[
 \mathcal K(N)\gg \left(\frac{N}{\log(2N)}\right)^{1/4}
 \qquad\text{\cite{Shankar2026Quarter}}.
\]
On 26 November 2026, Zhang \cite{Zhang2026} reported a counterexample
to the square-root conjecture: for every $\varepsilon>0$ there exist
arbitrarily large finite sets $A$ with $K(A)<\varepsilon\sqrt{|A|}$.
The accompanying project reports that the proof was generated by
Astra 6.2 under Zhang's prompting and subsequently formalized in Lean.
Thus the square-root conjecture for the cosine minimum is false,
whereas the question about the optimal power of the cosine minimum
remains open. These developments highlight both the progress on the
companion problem and the need to distinguish its one-sided extremum
from the absolute sine maximum studied here.

The purpose of this paper is to prove a fixed power improvement over the
orthogonality bound which answers the fixed-power sine question in the
comments to Problem~81 of Green's collection.
\begin{theorem}\label{sine:thm:main}
There exists an absolute constant \(c>0\) such that, for every \(N\ge1\),
\begin{equation}\label{sine:eq:main}
 \msin(N)\ge c\,\frac{N^{4/7}}{(\log(2N))^{9/7}}.
\end{equation}
\end{theorem}
In particular, this gives
\[
 \msin(N)\gg_\delta N^{1/2+\delta}
\]
for every fixed \(0<\delta<1/14\).

Together with Bourgain's construction, the theorem gives
\[
 c\,\frac{N^{4/7}}{(\log(2N))^{9/7}}
 \le\msin(N)\le C N^{2/3}.
\]
The exact order remains undetermined.

The proof is organized around the same broad extremal question that
appears in the work of Hu and Jing \cite{HuJing2026} on maximum
loneliness: what restrictions on a frequency set would follow if
every phase failed to give the desired value? Here those restrictions
are expressed through the fibers of signed representations. The
quantitative argument uses local counting, signed convolution, and
finite Taylor recovery. Section~\ref{sine:sec:setup} gives the common
viewpoint and introduces the quantities needed for the proof.

\subsection*{Related proof mechanisms}
A few days after obtaining the present proof, the author recalled Julian
Sahasrabudhe's work on problems of Littlewood and revisited some of his
papers and a 2020 online lecture~\cite{SahasrabudheLecture2020} that the
author had previously watched without studying the technical details
closely. This suggested that there might be some underlying connections
between the present approach and the ideas in two earlier works involving
Sahasrabudhe: the work of Ju\v{s}kevi\v{c}ius and Sahasrabudhe on cosine
polynomials with few zeros~\cite{JuskeviciusSahasrabudhe2021}, and the work
of Balister, Bollob\'as, Morris, Sahasrabudhe and Tiba on flat Littlewood
polynomials~\cite{BalisterEtAl2020}. In the former, a structured trigonometric
polynomial is perturbed by a random contribution concentrated in a
restricted frequency range; in the latter, a cosine component is
constructed first and the signs of a complementary sine component are
chosen using discrepancy estimates and local Taylor expansions. One possible common feature, at the level of strategy, is to preserve a
structured part of an object while controlling or modifying another part,
and to use that structure to obtain quantitative information unavailable
from unrestricted randomness or cancellation alone.

In the present argument, for each signed-sum fiber the
single generating polynomial $\Pi_y(z)$ records both the positive
representation mass at $z=1$ and its alternating mass at $z=-1$.
After a controlled deletion of representations, the negative counts
are confined to a short interval; finite Taylor data at $-1$ then
recover the mass at $1$.

The author also revisited an insightful comment by Mark Lewko~\cite{LewkoComment2017}
on Terence Tao's blog, which the author had encountered some years earlier.
As Lewko pointed out, a number of classical problems in harmonic analysis
and additive combinatorics can be viewed within a common framework:
given a mean-zero function $F$ on $\mathbb T$, one seeks quantitative
lower bounds, in terms of $|A|$, for
\[
 \sup_{t\in\mathbb T}\sum_{a\in A}F(at).
\]
The lonely runner conjecture, the sum-free subset problem, Chowla's
cosine problem, the Erd\H{o}s--Szekeres problem, and the sine-sum problem
are all related to this general perspective. Tao's reply to Lewko also
points out that methods which improve the union bound in the lonely
runner problem need not transfer to the other problems.

Although these connections have long been recognized, each of these
problems presents its own difficulties. The above references are brought
together here to highlight their common structural features. The reader
may find it worthwhile to read these works alongside one another and
explore possible deeper connections between the ideas underlying their
respective approaches.

\subsection*{Organization}
Section~\ref{sine:sec:setup} sets up the extremal problem in terms of
positive mass and signed representation fibers, and states the
comparison estimate from which the theorem follows.
Section~\ref{sine:sec:local} proves the local counting and cleaning
estimates. Section~\ref{sine:sec:witness-counting} controls representations
with different numbers of negative signs.
Sections~\ref{sine:sec:convolution} and~\ref{sine:sec:recovery} establish the
cancellation and recovery estimates, respectively.
We combine them in Section~\ref{sine:sec:main-proof}.

\subsection*{AI statement}
The author began exploring this problem with AI in August 2026, initially
using GPT-5.6 and subsequently GPT-6. The early investigations concerned both upper
and lower bounds for the Bourgain--Konyagin sine-sum problem. In particular, the author asked the models to
examine Bourgain's probabilistic construction and explore possible refinements involving
greedy selection, alternative energy functionals, and heuristic-guided Monte Carlo tree search. These attempts
did not produce an improvement over the known exponents.

Following the release of Tencent's Hunyuan 4 model, the author developed an AI-assisted
agent system in which GPT-6.1 Solo could coordinate up to twenty Hunyuan 4 subagents
working in parallel. The author directed this system to investigate how far the methods
developed in the recent work of Hu and Jing \cite{HuJing2026} on the Lonely Runner Conjecture could
be transferred to the Bourgain--Konyagin sine-sum problem. Particular attention was given to the arithmetic-complexity arguments and the role of GCD-sum estimates, including the Green--Walker
refinement.

In the course of this investigation, the agent system developed the argument underlying
the main result of the present paper, based on local counting estimates, signed representation
fibers, and the recovery of positive mass from cancellation data.

Although the resulting argument takes a rather different technical form, the author sees a
possible deeper connection with the methods used in the Lonely Runner problem. A common
feature is the trade-off between retained mass and the complexity of its representation. In the
Lonely Runner problem, the arithmetic-complexity argument extracts a substantial subset
of speeds admitting a simpler arithmetic description within a controlled rational box. In
the present problem, the corresponding structural restriction concerns the distribution of
negative-sign counts among representations of the same signed sum.

The underlying principle is to accept a quantitatively controlled loss of mass in exchange for
stronger structural rigidity. Crucially, this rigidity must then be converted into a quantitative
gain through an additional analytic mechanism. The two problems realize this principle in
different ways: through arithmetic structure and the complementary spillover mechanism in
the Lonely Runner problem, and through finite Taylor recovery in the present setting. In the
latter, the cost of discarding exceptional representations and the gain from controlling the
remaining mass enter into a nonlinear balance, ultimately producing a power improvement.

While these connections have not been formalized into a common mathematical framework,
the author believes that they may reflect a certain robustness of the underlying ideas across
different problems.

The author has been examining and revising the resulting proofs in detail and takes
responsibility for the mathematical content and its verification.

\subsection*{Acknowledgments}
The author thanks Benjamin Bedert for helpful discussions on the
distinction between Chowla's cosine problem and the Bourgain--Konyagin sine-sum problem,
particularly their different extremal behavior, the heuristic role of
nearly geometric frequency configurations in the latter, and for
sharing his perspective that $2/3$ may be the correct power exponent.
The author is especially grateful to Yifan Jing for completing the
arithmetic-complexity and geometric dichotomy arguments in their joint
work on the Lonely Runner Conjecture \cite{HuJing2026}, and for
encouraging the author to seek further applications of that proof.
This encouragement led the author back to the Bourgain--Konyagin sine-sum problem
and to the investigation of how the same structural ideas could yield
a power improvement in this setting.

\section{Proof setup and overview}\label{sine:sec:setup}

Throughout the main argument, fix a set \(A\subset\N\) with
\(|A|=N\), and write \(M=M(A)\).  Integrals on \(\T=\R/\Z\)
use normalized Haar measure \(dm(t)=dt\).
All logarithms are natural.  Constants denoted by \(C\) or \(c\)
are positive and absolute unless dependencies are indicated.
For a finitely supported measure on \(\Z\), \(\norm{\cdot}_1\)
denotes total variation, and
\[
 \widehat\nu(t)=\sum_{n\in\Z}\nu(n)e^{2\pi int}.
\]
Convolution powers of order zero are \(\delta_0\).
All representation counts are ordered.

\subsection{The extremal viewpoint and multiplicity}

The nesting in \eqref{sine:eq:minimax} is also present in maximum
loneliness.  If \(\|u\|_{\T}\) denotes the distance from \(u\)
to the nearest integer, the corresponding extremal quantity is
\[
 \inf_{\substack{V\subset\N\\|V|=N}}\ 
 \max_{t\in\T}\ \min_{v\in V}\|vt\|_{\T}.
\]
Both problems examine the orbit
\(t\mapsto(a_1t,\ldots,a_Nt)\) in \(\T^N\), uniformly over
the positive integer frequencies.  The observable on that orbit
is different: maximum loneliness uses the smallest coordinate
distance to an integer, whereas \eqref{sine:eq:minimax} uses the
absolute value of a sum of sines.  In particular, the latter
observable allows cancellation between coordinates.

The proof of Hu and Jing \cite[Section~2]{HuJing2026} studies
the incidence fibers over \(t\) through
\[
 N_\delta(t)=
 \sum_{v\in V}\mathbf1_{\{\|vt\|_{\T}\le\delta\}}.
\]
At \(\delta_0=1/(2N)\), the identity
\[
 \int_\T N_{\delta_0}\,dm=1
 \quad\Longrightarrow\quad
 \int_\T(N_{\delta_0}-1)_+\,dm
   =m\{t:N_{\delta_0}(t)=0\}
\]
turns excess multiplicity into uncovered measure.
Arithmetic estimates for overlaps at a common center and a dilation
inequality for overlaps at distinct centers then control this mass.

Here we also pass from a condition at every phase to a comparison
of mass on fibers.  The fibers will consist of signed representations
of the same integer, and their additional statistic will be the
number of negative signs.  Positive mass and cancellation can then
be recorded by two evaluations of one polynomial.
The comparison in this paper is supplied by a counting argument
and a finite Taylor functional.

\subsection{Signed representations and cancellation}

Let \(h\ge1\).  The original probability space is
\[
 \Omega_h=(A\times\{-1,1\})^h
\]
with the uniform product measure.

\begin{definition}[Signed paths]\label{sine:def:paths}
An ordered signed path of length \(h\) is
\[
 X=((a_1,\sigma_1),\ldots,(a_h,\sigma_h)).
\]
Its signed sum and negative count are
\[
 y(X)=\sum_{i=1}^h\sigma_i a_i,\qquad
 k(X)=|\{i:\sigma_i=-1\}|.
\]
The \(a_i\) are chosen independently and uniformly from \(A\),
and the signs independently and fairly.  Each path has original
probability mass \((2N)^{-h}\).
\end{definition}

The projection \(X\mapsto y(X)\) partitions the path space into
representation fibers.  Before imposing any restrictions, their
generating polynomials are
\[
 \Pi_y(z)=\frac1{(2N)^h}
          \sum_{\substack{X\in\Omega_h\\y(X)=y}}z^{k(X)},
 \qquad \sum_y\Pi_y(1)=1.
\]
Introduce the signed measure
\begin{equation}\label{sine:eq:full-measure}
 \mu=\frac1{2N}\sum_{a\in A}(\delta_a-\delta_{-a}).
\end{equation}
Then
\[
 \Pi_y(-1)=\mu^{*h}(y),\qquad
 \widehat\mu(t)=\frac{iS_A(t)}N.
\]
Thus the pointwise bound \(|S_A(t)|\le M\) gives information
about cancellation within the fibers.
More precisely, Parseval and the number of unordered multisets
of signed frequencies imply
\[
 \norm{\mu^{*r}}_1
 \le\left(\frac{CM}{\sqrt{Nr}}\right)^r
 \qquad(1\le r\le N);
\]
see Lemma~\ref{sine:lem:powers}.  The quantity controlled is the
total variation \(\sum_y|\Pi_y(-1)|\).
The signed total \(\sum_y\Pi_y(-1)\) itself is zero for every
\(h\ge1\), independently of \(M\).

The values at \(z=-1\) alone cannot recover positive mass:
already \(1+z\) vanishes there.  We shall control a collection of
Taylor coefficients at \(-1\), and use information on the range
of negative counts in each fiber to recover its mass at \(1\).

\subsection{Restricting paths while retaining mass}

Partition \(A\), in increasing order, into \(G\) consecutive sets
\(B_1,\ldots,B_G\), whose cardinalities \(n_j=|B_j|\) differ by at most
one.  We call these sets \emph{rank intervals}.  Set
\[
 T_1=1,\qquad T_j=\max B_{j-1}\quad(j\ge2),\qquad
 n_*=\min_j n_j.
\]
Every element in a rank interval strictly below \(B_j\) is at most
\(T_j\).  If \(G\le N/2\), then
\begin{equation}\label{sine:eq:bin-sizes}
 \frac{N}{2G}\le n_*\le n_j\le \frac{2N}{G}.
\end{equation}

For now let \(C_j\subset B_j\) be arbitrary subsets, put
\[
 A_c=\bigcup_j C_j,\qquad \eta=1-\frac{|A_c|}{N},
\]
and call a path \emph{admissible} if all its frequencies lie
in \(A_c\) and its rank intervals are pairwise distinct.
These restrictions depend only on the frequencies, not on their
signs.  Their role is to make the largest unmatched rank interval
in a pair of representations detectable from the preceding choices.
The construction of the \(C_j\) is given in
Proposition~\ref{sine:prop:cleaning}.

\begin{lemma}[Mass of admissible paths]\label{sine:lem:path-mass}
Suppose \(\max_j n_j/N\le2/G\), and let \(m_0\) be the original
probability that a path is admissible.  If
\(\eta+2h/G<1\), then
\begin{equation}\label{sine:eq:path-mass}
 m_0\ge (1-\eta-2h/G)^h.
\end{equation}
\end{lemma}
\begin{proof}
Conditional on any admissible prefix, the next independent frequency
is unclean with probability \(\eta\), and it belongs to one of the
previously used rank intervals with probability at most \(2h/G\).
Multiplying the resulting conditional lower bounds proves the claim.
\end{proof}

For the admissible paths define
\begin{equation}\label{sine:eq:Py}
 P_y(z)=\frac1{(2N)^h}
 \sum_{\substack{X\ \mathrm{admissible}\\y(X)=y}}z^{k(X)}.
\end{equation}
The coefficient of \(z^k\) is the original probability mass of
the admissible representations of \(y\) with \(k\) negative signs.
In particular,
\[
 \sum_yP_y(1)=m_0,\qquad
 \deg P_y\le h,\qquad [z^k]P_y(z)\ge0.
\]
We always keep this original normalization.  Conditioning on
admissibility would change the independence used in the counting
argument.

\subsection{Two estimates for the same exceptional mass}

We will arrange three properties of the clean subsets, with
parameters \(K\ge1\) and \(R>0\):
\begin{enumerate}
\item every \(a\in C_j\) satisfies \(a>100hT_j\);
\item every interval of length \(4hT_j\) contains at most \(K\)
elements of \(C_j\);
\item for every \(u>0\),
\(\lvert A\cap[u/3,3u]\rvert\le R\).
\end{enumerate}
Write
\begin{equation}\label{sine:eq:setup-p}
 p=R/n_*.
\end{equation}
The first property separates successive occupied ranks.  The
second bounds the choices left in one rank interval after a sum
has been specified.  The third gives a conditional probability
bound \(p\) for a fresh frequency to belong to a prescribed
multiplicative interval.  It is the size of the original bin,
at least \(n_*\), that enters the probability denominator.

Fix \(1\le s\le h\), and set \(g=h-s\).
Call an admissible path exceptional if it has an admissible
same-sum witness with a negative count differing by more than \(g\).
Its original probability is
\begin{equation}\label{sine:eq:exceptional-mass}
 \beta_g=
 \Prob\left\{
 \begin{array}{l}
 X\text{ is admissible and there is an admissible }Y\\
 y(Y)=y(X),\quad |k(Y)-k(X)|>g
 \end{array}\right\}.
\end{equation}
This counts the mass of paths that have a witness; the witness
is not sampled as an independent random path.

The counting estimate in Lemma~\ref{sine:lem:witness} gives
\begin{equation}\label{sine:eq:overview-counting}
 \beta_g\le C_0^hK^hp^g.
\end{equation}
To understand its form, scan two same-sum representations in
decreasing rank order.  A large difference in negative counts
forces many marked steps containing a true coordinate.
A marked true-only step has expected number of extensions at
most \(p\); a marked shared step with opposite signs has expected
number at most \(2pK\).  The latter estimate separates the cases
according to which frequency is larger, and in one case enumerates
the comparison frequency before averaging over the true one.
Each ordinary comparison occupancy costs at most \(K\).
A fixed reveal order permits these conditional expectations
to be iterated, giving \eqref{sine:eq:overview-counting}.

Remove all exceptional paths, and let \(Q_y\) be the generating
polynomials of those that remain.  Any two retained paths in a
fiber now have negative counts differing by at most \(g\).
Consequently
\[
 \operatorname{diam}(\supp Q_y)\le g\quad(Q_y\ne0),
 \qquad
 \sum_yQ_y(1)\ge m_0-\beta_g.
\]
Here support means the set of exponents with nonzero coefficients.
We delete the paths participating in a large negative-count
difference; the definition does not require deleting an entire
fiber.

The analytic estimate goes in the other direction.  A finite
Taylor functional recovers each \(Q_y(1)\) from data at \(-1\).
Its cost on a deleted path is at most \(9^h\), while signed
convolution controls the Taylor coefficient measures of the
original \(P_y\).  With
\begin{equation}\label{sine:eq:ar}
 a_r=\frac{M}{\sqrt{Nr}}+\eta+\frac{2h}{G}
                                  +\sqrt{\frac rG},
 \qquad 1\le r\le h,
\end{equation}
Proposition~\ref{sine:prop:recovery} gives
\begin{equation}\label{sine:eq:overview-recovery}
 m_0\le(1+9^h)\beta_g+
             \sum_{r=s}^h\binom hr(C_1a_r)^r.
\end{equation}
The four terms in \(a_r\) record, respectively, Fourier
cancellation, deleted frequencies, forbidden rank intervals,
and the correction for repeated rank labels.
Both estimates concern the same exceptional mass \(\beta_g\).

\begin{proposition}[Comparison of mass and cancellation]
\label{sine:prop:comparison}
There are absolute constants \(C_0,C_2\ge1\) with the following
property.  Suppose
\(1\le s\le h<G\le N/2\), and suppose the clean subsets
satisfy the three properties above.  If \(\eta+2h/G<1\), then
\begin{equation}\label{sine:eq:comparison}
 (1-\eta-2h/G)^h
 \le (1+9^h)C_0^hK^hp^{h-s}
       +\sum_{r=s}^h\left(C_2\frac hr a_r\right)^r.
\end{equation}
\end{proposition}

The proof is completed at the end of Section~\ref{sine:sec:recovery}.
The left-hand side is a lower bound for the original mass of
admissible paths, before exceptional paths are deleted.
The first term on the right is the cost of removing
paths with a large negative-count difference; the second is the
amount recoverable from the cancellation estimates.
A contradiction results when both are too small.

There are two points in this comparison that require quantitative
care.  First, restricting to distinct rank intervals destroys the
simple convolution power.  An exact permutation identity in
Section~\ref{sine:sec:convolution} controls this restriction without a
factorial loss.  Second, after \(\ell\) Taylor derivatives the
remaining order is \(r=h-\ell\).  The recovery coefficient costs
\(2^\ell C^r\), while the nonnegative atoms at the derivative
positions have total mass at most \(2^{-\ell}\).
Their cancellation retains the exponent \(r\), which is needed
when \(s\) is much smaller than \(h\).

\subsection{How the parameters enter}

The positive-kernel estimates and the cleaning proposition give,
for any \(\Lambda\ge1\),
\[
 \eta\le\frac{CGM\log(2h)}N+\Lambda^{-1},
 \qquad
 K\le\max\{1,C\Lambda M^2G/N\},
 \qquad p\le CMG/N.
\]
Thus all quantities in \eqref{sine:eq:comparison} are controlled by
\(N,M,h,G,\Lambda\), with no dependence on the largest frequency.
At the level of powers, writing
\[
 M=N^{1/2+\delta},\qquad
 h=N^\alpha,\qquad G=N^{\alpha+o(1)}
\]
exhibits the two constraints
\[
 \alpha>2\delta,
 \qquad 2\alpha+3\delta<\tfrac12.
\]
The first comes from convolution cancellation, the second from
the counting product \(Kp\), with the auxiliary losses taken
subpolynomially.  They allow precisely \(\delta<1/14\).
Section~\ref{sine:sec:main-proof} chooses the logarithmic factors and
constants at the endpoint, and derives \eqref{sine:eq:main} from
\eqref{sine:eq:comparison}.

\section{Local counting estimates and cleaning}\label{sine:sec:local}

The pointwise bound on the sine sum first gives two positive counting
estimates.  These control multiplicative concentration and close pairs,
respectively.  We then use them to construct the clean subsets from
Section~\ref{sine:sec:setup}, retaining most of the original frequencies.

\subsection{Multiplicative intervals and close pairs}

\begin{lemma}[Multiplicative intervals]\label{sine:lem:shell}
For every \(u>0\),
\begin{equation}\label{sine:eq:shell}
 |A\cap[u,2u]|\le C M.
\end{equation}
Consequently, for \(v\ge u>0\),
\begin{equation}\label{sine:eq:long-shell}
 |A\cap[u,v]|\le C M\bigl(1+\log(v/u)\bigr).
\end{equation}
In particular, \(|A\cap[u/3,3u]|\le C_{\mathrm{sh}}M\) for every \(u>0\).
\end{lemma}
\begin{proof}
The density \(2\pi u e^{-2\pi ut}\) has total mass one on \([0,\infty)\), and
\[
 \int_0^\infty 2\pi u e^{-2\pi ut}S_A(t)\dd t
 =\sum_{a\in A}\frac{au}{a^2+u^2}
 =\sum_{a\in A}\frac{a/u}{1+(a/u)^2}\le M.
\]
Every summand is nonnegative, and it is at least \(2/5\) when
\(u\le a\le2u\).  This proves \eqref{sine:eq:shell}.  Covering \([u,v]\)
by \(O(1+\log(v/u))\) intervals of this form proves
\eqref{sine:eq:long-shell}.
\end{proof}

\begin{lemma}[Close pairs]\label{sine:lem:pairs}
For every real \(H\ge1\),
\begin{equation}\label{sine:eq:pairs}
 \#\{(a,b)\in A^2:a,b\ge H,\ |a-b|\le H\}
 \le C_{\mathrm{pair}}M^2.
\end{equation}
The pairs in this count are ordered.
\end{lemma}
\begin{proof}
Put \(\rho=e^{-1/H}\), and let
\[
 P_\rho(t)=\sum_{n\in\Z}\rho^{|n|}e^{2\pi int}
 =\frac{1-\rho^2}{1-2\rho\cos(2\pi t)+\rho^2}
\]
be the Poisson kernel.  It is nonnegative and has integral one.
The product-to-sum identity gives
\[
 \int_{\T}2S_A(t)^2P_\rho(t)\,dm(t)
 =\sum_{a,b\in A}
 \left(e^{-|a-b|/H}-e^{-(a+b)/H}\right)\le2M^2.
\]
All summands are nonnegative because \(a,b>0\).  A pair counted on
the left-hand side of \eqref{sine:eq:pairs} contributes at least
\(e^{-1}-e^{-2}\).  The conclusion follows.
\end{proof}

\subsection{Cleaning the rank intervals}

Recall the rank intervals \(B_j\), their sizes \(n_j\), and the
preceding-frequency scales \(T_j\) from Section~\ref{sine:sec:setup}.
Their cardinalities, rather than the size of the frequencies, determine
the number of rank intervals used in the construction.

\begin{proposition}[Cleaning]\label{sine:prop:cleaning}
Let \(h\ge1\), \(1\le G\le N/2\), and \(\Lambda\ge1\).
There are subsets \(C_j\subset B_j\), with union \(A_c\), such that:
\begin{enumerate}
\item every \(a\in C_j\) satisfies \(a>100hT_j\);
\item the deleted proportion \(\eta=1-|A_c|/N\) satisfies
\begin{equation}\label{sine:eq:eta-general}
 \eta\le \frac{C GM\log(2h)}N+\frac1\Lambda;
\end{equation}
\item every interval of length \(4hT_j\) contains at most \(K\)
elements of \(C_j\), where one may take
\begin{equation}\label{sine:eq:K-general}
 K=\max\left\{1,\frac{C\Lambda M^2G}{N}\right\}.
\end{equation}
\end{enumerate}
Moreover, if \(i<j\), \(a\in C_i\), and \(b\in C_j\), then \(b>100h\,a\).
\end{proposition}
\begin{proof}
First remove all \(a\in B_j\) with \(a\le100hT_j\).
For \(j\ge2\) these points lie in \((T_j,100hT_j]\); for \(j=1\)
they lie in \([1,100h]\).  Lemma~\ref{sine:lem:shell} bounds their number
by \(CM\log(2h)\) in each rank interval.

For the remaining points of \(B_j\), put \(H_j=4hT_j\) and let
\(v_{j,\ell}\) be the number in
\([\ell H_j,(\ell+1)H_j)\), \(\ell\in\Z\).
All these frequencies exceed \(H_j\), so Lemma~\ref{sine:lem:pairs} gives
\[
 \sum_{\ell\in\Z}v_{j,\ell}^{\,2}\le C_{\mathrm{pair}}M^2.
\]
Remove every grid interval whose occupancy exceeds
\[
 R_j=\frac{C_{\mathrm{pair}}\Lambda M^2}{n_j}.
\]
The number of points removed at this second stage is at most
\[
 \sum_{v_{j,\ell}>R_j}v_{j,\ell}
 \le R_j^{-1}\sum_\ell v_{j,\ell}^{\,2}
 \le n_j/\Lambda.
\]
Summing both deletion estimates proves \eqref{sine:eq:eta-general}.
Any interval of length \(H_j\) meets at most three grid intervals
relevant to the count, and each surviving grid interval has occupancy at
most \(R_j\).  Thus the required local count is at most
\(3C_{\mathrm{pair}}\Lambda M^2/n_*\), which is bounded as in
\eqref{sine:eq:K-general} by \eqref{sine:eq:bin-sizes}.
Finally \(a\le T_j\) for \(i<j\), whereas \(b>100hT_j\).
\end{proof}

\section{Representations with different negative counts}\label{sine:sec:witness-counting}

A sum fiber can contain many representations.  What matters for
recovery is how far their numbers of negative signs can differ.
We bound the original mass of paths participating in a large such
difference by comparing each path with its possible witnesses.

We retain the ordered rank intervals and path notation of Section~\ref{sine:sec:setup}. The following lemma also applies to unequal nonempty rank intervals; write $n_*=\min_j|B_j|$. The clean subsets $C_j$ may be empty.

\begin{lemma}[Witness counting]\label{sine:lem:witness}
Let $h\ge1$ and $0\le g\le h$ be integers.  Suppose that $K\ge1$ and $R>0$
satisfy the following conditions:
\begin{enumerate}
 \item Every $a\in C_j$ satisfies $a>100hT_j$.
 \item Every interval of length $4hT_j$ contains at most $K$ elements of
 $C_j$.
 \item For every real $D\ne0$,
 \[
  \bigl|A\cap[|D|/3,3|D|]\bigr|\le R.
 \]
\end{enumerate}
Put $p=R/n_*$.  Let $\mathcal E_g$ be the event that $X$ is admissible and
there is an admissible path $Y$ such that
\[
 y(Y)=y(X),\qquad |k(Y)-k(X)|>g.
\]
There is an absolute constant $C$ such that
\begin{equation}\label{sine:eq:witness-bound}
 \mathbb P(\mathcal E_g)\le C^hK^hp^g.
\end{equation}
The probability in \eqref{sine:eq:witness-bound} is taken in the original
product space; in particular, it is not conditional on admissibility.
\end{lemma}

\begin{proof}
We refer to $X$ as the true path and to a possible witness $Y$ as the
comparison path.  The comparison path is to be enumerated, not sampled.

\smallskip
\noindent\emph{Conditioning and finite guesses.}
Condition first on all the bin labels and signs of $X$.  If any two of
these labels coincide, the event in \eqref{sine:eq:witness-bound} is empty.
Otherwise, order the true positions by decreasing bin label.  This
permutation of positions is determined by the conditioned data.  In this
order the true frequencies are still independent, each uniform in its
specified original bin.  We have not conditioned on any frequency being
clean.

Order a possible comparison path in the same way, and merge the two lists
of occupied bins.  Each step of the merged list is of one of three types:
true only, comparison only, or shared.  A merge word has at most $2h$
steps, exactly $h$ true occupancies, and exactly $h$ comparison occupancies.
There are at most $C_1^h$ possible merge words.  We also guess the $h$
comparison signs, in decreasing bin order, and a set of $g$ marked true
positions.  These choices have total number at most $C_2^h$.

To see why these guesses cover every witness under consideration, let $u$
be the number of shared bins in which the signs are opposite, and let $m$
be the number of true-only bins.  There are also $m$ comparison-only bins,
because both paths have length $h$.  Shared bins with equal signs make no
contribution to $k(X)-k(Y)$, and hence
\begin{equation}\label{sine:eq:witness-mark-count}
 |k(X)-k(Y)|\le u+m.
\end{equation}
If the left-hand side is greater than $g$, we may mark $g$ true positions,
each belonging either to a true-only step or to a shared step with opposite
signs.  We discard guesses for which a marked shared step has equal signs.
For the remaining guesses the identities of all marked steps are fixed
before any true frequency is revealed.

There is no factorial cost for ordering the comparison path: the existence
of a witness, its signed sum, and its number of negative signs are all
unchanged by permutation.  We enumerate only its canonical decreasing-bin
order.  Nor do we guess the labels of comparison-only bins; those labels
will be determined by the current state.

\smallskip
\noindent\emph{The scan and its local cutoff.}
Fix one of the guesses above.  We scan the merge word from high bins to
low bins.  A state records the comparison frequencies already chosen,
the last processed bin label, and the prefix difference
\[
 D=\sum_{\text{processed true positions}}\sigma_i a_i
   -\sum_{\text{processed comparison positions}}\tau_i b_i.
\]
The initial difference is zero.  States are counted with multiplicity,
so two different partial comparison paths are counted separately even if
their differences coincide.

At a step in bin $B_j$, retain only clean choices, enforce the guessed
merge word and strictly decreasing bin order, and impose
\begin{equation}\label{sine:eq:witness-local-cutoff}
 |D_{\mathrm{new}}|\le2hT_j.
\end{equation}
At a step containing a true occupancy, the bin is the next true bin in
the fixed decreasing list, and its true frequency is now revealed.
All consistency checks on bin order use only the fixed true labels and
the bins already chosen.  For example, a comparison-only bin must precede
the next unprocessed true bin, if there is one.

Every genuine witness compatible with the guesses survives this scan.
Indeed, after processing $B_j$, both remaining tails lie in lower bins;
each frequency in these tails is at most $T_j$.  Since there are at most
$2h$ remaining terms and the complete sums agree, their prefix difference
satisfies \eqref{sine:eq:witness-local-cutoff}.  The scan may retain additional
partial paths that have no genuine continuation.  Keeping such paths is
harmless, and all transition estimates below use only the local cutoff.

\smallskip
\noindent\emph{Comparison-only steps and ordinary transitions.}
Suppose first that a comparison-only step chooses a clean frequency
$b\in C_j$, with its already guessed sign $\tau$.  The cutoff gives
\[
 |D-\tau b|\le2hT_j<b/50.
\]
Consequently $D\ne0$ and
\begin{equation}\label{sine:eq:witness-comparison-shell}
 b\in[|D|/2,2|D|].
\end{equation}
Clean frequencies in different bins differ by a factor greater than
$100h$: if $i<j$, then every $a\in B_i$ satisfies $a\le T_j$, whereas
every $b\in C_j$ satisfies $b>100hT_j$.  The interval in
\eqref{sine:eq:witness-comparison-shell} therefore meets at most one clean
bin.  Thus this bin, if it exists, is determined by the old difference
$D$.  Once the bin is determined, \eqref{sine:eq:witness-local-cutoff} confines
$b$ to an interval of length $4hT_j$, giving at most $K$ children.
If $D=0$, there are no children.

At an unmarked shared step, reveal the true frequency $a$ in its fixed
bin $B_j$.  For the fixed signs, the cutoff is
\[
 |D+\sigma a-\tau b|\le2hT_j,
\]
so the possible clean comparison frequencies again lie in an interval of
length $4hT_j$.  There are at most $K$ of them.  At an unmarked true-only
step there is at most one child.  Thus each unmarked comparison occupancy
costs at most a factor $K$.

\smallskip
\noindent\emph{Marked true-only steps.}
For a marked true-only step in $B_j$, a surviving value satisfies
\[
 |D+\sigma a|\le2hT_j<a/50.
\]
It follows that $D\ne0$ and $a\in[|D|/3,3|D|]$.  Conditional on all
previously revealed true values, the fresh true frequency is uniform in
the original bin $B_j$.  The shell contains at most $R$ elements of $A$,
so the conditional expected number of children is at most
\[
 R/n_j\le p.
\]
The requirement that the frequency be clean can only decrease this
expectation.

\smallskip
\noindent\emph{Marked shared steps.}
At such a step the two signs are opposite.  Writing $a$ for the fresh
true frequency and $b$ for a comparison frequency in the same bin $B_j$,
the cutoff becomes
\begin{equation}\label{sine:eq:witness-opposite-cutoff}
 |D+\sigma(a+b)|\le2hT_j.
\end{equation}
If $b_* =\max(a,b)$, then $b_*>100hT_j$ and
$b_*\le a+b\le2b_*$.  Therefore every retained pair has $D\ne0$ and
\begin{equation}\label{sine:eq:witness-dominant-shell}
 b_*\in[|D|/3,3|D|].
\end{equation}
We split the children into the disjoint cases $a\ge b$ and $b>a$.

In the first case the true frequency lies in the shell in
\eqref{sine:eq:witness-dominant-shell}, an event of conditional probability at
most $p$.  For every revealed value of $a$, there are at most $K$ choices
of $b$, by the window condition.  This case contributes at most $pK$ to
the conditional expectation.

In the second case, before revealing $a$, enumerate the at most $R$
possible values of $b$ in the shell in
\eqref{sine:eq:witness-dominant-shell}.  For each fixed $b$,
\eqref{sine:eq:witness-opposite-cutoff} confines the clean true value $a$ to an
interval of length $4hT_j$.  There are at most $K$ such values in $C_j$,
and hence their conditional probability is at most $K/n_j$.  Summing over
$b$ gives at most
\[
 R K/n_j\le pK.
\]
No independence between these events is needed.  The conditional expected
number of children at a marked shared step is consequently at most $2pK$.

\smallskip
\noindent\emph{Iteration of conditional expectations.}
For a fixed merge word, the number and identities of the true coordinates
read before each step are predetermined.  Let $\mathcal F_t$ be the
sigma-algebra generated by the true frequencies read before step $t$,
in addition to the conditioned labels and signs.  All states present
before that step are $\mathcal F_t$-measurable.  If the step reads a true
frequency, that frequency is independent of $\mathcal F_t$ and uniform in
its original bin.

Different states use the same fresh true frequency, but linearity of
conditional expectation gives
\[
 \mathbb E\left[
   \sum_{\text{old states}}\#\{\text{children of that state}\}
   \,\middle|\,\mathcal F_t\right]
 =\sum_{\text{old states}}
   \mathbb E\left[\#\{\text{children}\}\mid\mathcal F_t\right].
\]
Thus the transition bounds just proved can be iterated without any
independence assumption between branches.  There are exactly $h$
comparison occupancies and $g$ marked true steps.  The expected number
of branches surviving the complete scan is at most
\[
 2^g K^h p^g.
\]
Every compatible witness yields at least one such branch.  Markov's
inequality therefore bounds the conditional probability of a compatible
witness by the same expression.  Taking the union over at most $C_2^h$
guesses, and finally averaging over the true bin labels and signs, proves
\eqref{sine:eq:witness-bound} after enlarging the absolute constant $C$.
\end{proof}

\begin{corollary}[Trimming the fibers]\label{sine:cor:trim-fibers}
Under the hypotheses of Lemma~\ref{sine:lem:witness}, one can remove admissible
paths of original probability mass at most $C^hK^hp^g$ so that any two
remaining paths with the same signed sum have numbers of negative signs
differing by at most $g$.
\end{corollary}

\begin{proof}
Remove every admissible path having an admissible witness as in
\eqref{sine:eq:witness-bound}.  The lemma bounds the removed mass.  If two
remaining paths violated the stated conclusion, either would be a witness
for the other, contradicting their retention.
\end{proof}

\section{Cancellation for distinct rank intervals}\label{sine:sec:convolution}

The Fourier bound controls unrestricted convolution powers.  For
the admissible paths, we must additionally exclude repeated rank
labels.  We prove a total-variation estimate that remains uniform
when some rank intervals have already been used at Taylor derivative
positions.

Recall the signed measure \(\mu\) in \eqref{sine:eq:full-measure}.
For each clean subset, define
\begin{equation}\label{sine:eq:measures}
 \mu_j=\frac1{2N}\sum_{a\in C_j}(\delta_a-\delta_{-a}),\qquad
 \omega_j=\frac1{2N}\sum_{a\in C_j}\delta_{-a}.
\end{equation}
In particular,
\begin{equation}\label{sine:eq:measure-masses}
 \widehat\mu=\frac{iS_A}{N},\qquad
 \sum_j\norm{\mu_j}_1\le1,\qquad
 \max_j\norm{\mu_j}_1\le2/G,\qquad
 \sum_j\norm{\omega_j}_1\le\tfrac12.
\end{equation}
The clean subsets need not satisfy the separation property in this
section: only their total deleted mass and the rank-interval sizes matter.

\begin{lemma}[Convolution powers]\label{sine:lem:powers}
For \(1\le j\le N\),
\begin{equation}\label{sine:eq:power-estimate}
 \norm{\mu^{*j}}_1
 \le\left(\frac{CM}{\sqrt{Nj}}\right)^j.
\end{equation}
Consequently, if \(1\le r\le N\) and \(0\le j\le r\), then
\begin{equation}\label{sine:eq:uniform-powers}
 \norm{\mu^{*j}}_1
 \le C^r\left(\frac{M}{\sqrt{Nr}}\right)^j,
\end{equation}
where \(\mu^{*0}=\delta_0\).
\end{lemma}
\begin{proof}
Commutativity shows that every point of the support of \(\mu^{*j}\)
is a sum of an unordered multiset of \(j\) atoms from the \(2N\)
signed frequencies.  Hence
\[
 |\supp(\mu^{*j})|
 \le\binom{2N+j-1}{j}
 \le(CN/j)^j.
\]
Different multisets may have the same sum, which only reduces this
upper bound.  Parseval and \eqref{sine:eq:measure-masses} give
\[
 \norm{\mu^{*j}}_2^2
 =\int_{\T}|\widehat\mu(t)|^{2j}\,dm(t)
 \le(M/N)^{2j}.
\]
Cauchy--Schwarz on the support proves \eqref{sine:eq:power-estimate}.
For \(1\le j\le r\),
\[
 (r/j)^{j/2}
 =\exp\!\left(\frac r2\frac jr\log\frac rj\right)
 \le e^{r/(2e)}.
\]
This proves \eqref{sine:eq:uniform-powers}; the case \(j=0\) is immediate.
\end{proof}

Let \(1\le h<G\), and let \(\mathcal B\subset\{1,\ldots,G\}\)
be obtained by forbidding at most \(h\) rank intervals.  Set
\[
 \mu^\circ=\sum_{j\in\mathcal B}\mu_j,\qquad
 \nu_r(\mathcal B)=
 \sum_{\substack{j_1,\ldots,j_r\in\mathcal B\\
                 j_1,\ldots,j_r\ \mathrm{distinct}}}
       \mu_{j_1}*\cdots*\mu_{j_r}.
\]
The last sum is over ordered choices.  For \(1\le r\le h\), use \(a_r\) as defined in \eqref{sine:eq:ar}.

\begin{proposition}[Uniform distinct-interval bound]\label{sine:prop:conv}
Suppose \(1\le h<G\le N\), the original rank intervals have size at
most \(2N/G\), and \(|A\setminus A_c|=\eta N\).
For \(1\le r\le h\) and every choice of at most \(h\) forbidden
rank intervals,
\begin{equation}\label{sine:eq:distinct-convolution}
 \norm{\nu_r(\mathcal B)}_1\le(Ca_r)^r.
\end{equation}
The constant is independent of the forbidden intervals, the clean
subsets, and all parameters.
\end{proposition}
\begin{proof}
First,
\begin{equation}\label{sine:eq:perturbation}
 \norm{\mu-\mu^\circ}_1\le\eta+2h/G.
\end{equation}
Apply the convolution binomial formula to
\(\mu^\circ=\mu-(\mu-\mu^\circ)\), using
\eqref{sine:eq:uniform-powers} for all powers at once.  For \(0\le j\le r\),
\begin{equation}\label{sine:eq:perturbed-powers}
 \norm{(\mu^\circ)^{*j}}_1
 \le C^r\left(\frac{M}{\sqrt{Nr}}+\eta+\frac{2h}{G}\right)^j
 \le C^r a_r^j.
\end{equation}
Only one factor \(C^r\) is taken outside the binomial sum.

We use the exact identity
\begin{equation}\label{sine:eq:permutation}
 \nu_r(\mathcal B)=
 \sum_{\pi\in S_r}\sgn(\pi)
 \underset{C'\in\Cyc(\pi)}{*}
 \left(\sum_{j\in\mathcal B}\mu_j^{*|C'|}\right).
\end{equation}
To verify it, fix an assignment \(f:\{1,\ldots,r\}\to\mathcal B\).
In the expansion on the right, its coefficient is
\[
 \prod_{j\in\mathcal B}
 \left(\sum_{\sigma\in S_{|f^{-1}(j)|}}\sgn(\sigma)\right).
\]
A factor vanishes if its fiber has size at least two, by pairing
permutations with their compositions with a fixed transposition.
If every fiber has size at most one, all factors equal one.
This gives exactly the ordered sum on the left.

Fix a permutation \(\pi\), let \(m\) be its number of nonfixed
points, and put \(k=r-|\Cyc(\pi)|\).  Each nontrivial cycle of
length \(\ell\) contributes \(\ell-1\ge\ell/2\) to \(k\);
thus \(k\ge m/2\).  All fixed points together contribute
\((\mu^\circ)^{*(r-m)}\), whose norm is bounded by
\(C^r a_r^{r-m}\) using \eqref{sine:eq:perturbed-powers}.
For a nontrivial cycle of length \(\ell\),
\[
 \left\|\sum_{j\in\mathcal B}\mu_j^{*\ell}\right\|_1
 \le \sum_{j\in\mathcal B}\norm{\mu_j}_1^\ell
 \le (2/G)^{\ell-1}.
\]
The product of these cycle bounds is \((2/G)^k\).

The number of permutations with \(r-|\Cyc(\pi)|=k\) is
\[
 [x^k]\prod_{i=0}^{r-1}(1+ix)
 \le\binom rk r^k\le2^r r^k.
\]
The polynomial identity follows, for example, by inserting successive
elements into an existing cycle or making a new singleton cycle.
For a fixed pair \((k,m)\), the total contribution in norm is therefore
at most
\[
 C^r a_r^{r-m}(r/G)^k.
\]
Since \(r/G<1\), \(k\ge m/2\), and \(a_r\ge\sqrt{r/G}\),
\[
 (r/G)^k\le(r/G)^{m/2}\le a_r^m.
\]
There are at most \((r+1)^2\) pairs \((k,m)\), a factor which is
absorbed into \(C^r\).  Summing \eqref{sine:eq:permutation} proves
\eqref{sine:eq:distinct-convolution}.
\end{proof}

\section{Recovering mass in each representation fiber}\label{sine:sec:recovery}

Recall the polynomials \(P_y\) in \eqref{sine:eq:Py}.  After the exceptional
paths have been removed, the remaining negative counts in each fiber
occupy an interval of controlled width.  We now use this information
to recover positive mass from Taylor data at \(-1\).
The functional need not be a positive operator; its action on the
retained polynomial is exact, and its action on deleted paths is
bounded separately.

\begin{proposition}[Mass recovery]\label{sine:prop:recovery}
Assume the hypotheses of Proposition~\ref{sine:prop:conv}, and let
\(1\le s\le h\), \(d=h-s\).  Suppose a collection of admissible
paths of original mass at most \(\beta\) has been deleted, and the
remaining polynomials \(Q_y\) satisfy
\begin{equation}\label{sine:eq:width}
 \operatorname{diam}(\supp Q_y)\le d
 \quad\hbox{whenever }Q_y\ne0.
\end{equation}
Here the support is the set of exponents with nonzero coefficients.
Then
\begin{equation}\label{sine:eq:master-comparison}
 m_0-(1+9^h)\beta
 \le \sum_{r=s}^h\binom hr(Ca_r)^r
 \le \sum_{r=s}^h\left(C\frac hr a_r\right)^r,
\end{equation}
with \(a_r\) as in \eqref{sine:eq:ar} and an absolute constant \(C\).
\end{proposition}
\begin{proof}
\emph{The recovering functional.}
For \(Q_y\ne0\), let \(m_y\) be its lowest exponent and set
\(\kappa_y=\min(m_y,s)\).  For \(Q_y=0\), set \(\kappa_y=0\).
In all cases \(0\le\kappa_y\le s\), and
\(z^{-\kappa_y}Q_y(z)\) is a polynomial of degree at most \(d\).
Indeed, if \(m_y\le s\), this follows from \eqref{sine:eq:width};
if \(m_y>s\), it follows from \(\deg Q_y\le h=s+d\).

Define a linear functional on polynomials of degree at most \(h\) by
\begin{equation}\label{sine:eq:functional}
 \mathcal L_y(P)
 =\sum_{j=0}^d 2^j[v^j]
       \bigl((-1+v)^{-\kappa_y}P(-1+v)\bigr).
\end{equation}
The notation \([v^j]\) denotes the Taylor coefficient at \(v=0\).
The expression is defined by finitely many coefficients even when
\(z^{-\kappa_y}P(z)\) has negative powers.  For \(Q_y\), however,
the shifted expression is a polynomial of degree at most \(d\),
and the exact finite Taylor formula at \(z=-1\), evaluated at \(z=1\),
gives
\begin{equation}\label{sine:eq:exact-recovery}
 \mathcal L_y(Q_y)=Q_y(1).
\end{equation}
No convergence of an infinite Taylor series at \(v=2\) is used.

For \(0\le m\le h\) and \(0\le j\le d\), the positive or negative
binomial expansion gives
\[
 \left|[v^j](-1+v)^{m-\kappa_y}\right|\le\binom{2h}{j}.
\]
In the negative-exponent case the coefficient has magnitude
\(\binom{\kappa_y-m+j-1}{j}\), whose top entry is at most \(2h-1\).
Consequently,
\begin{equation}\label{sine:eq:functional-norm}
 |\mathcal L_y(z^m)|\le
 \sum_{j=0}^{d}2^j\binom{2h}{j}\le9^h.
\end{equation}
Since \(P_y-Q_y\) has nonnegative coefficients and
\(\sum_y(P_y(1)-Q_y(1))\le\beta\), we obtain
\begin{equation}\label{sine:eq:recovery-lower}
 \sum_y|\mathcal L_y(P_y)|
 \ge m_0-(1+9^h)\beta.
\end{equation}

\emph{The coefficient cost depends on the remaining order.}
The coefficient of \([v^\ell]P_y(-1+v)\) in
\eqref{sine:eq:functional}, for \(0\le\ell\le d\), has magnitude at most
\begin{equation}\label{sine:eq:coefficient-cost}
 2^\ell\sum_{i=0}^{d-\ell}2^i
       \left|[v^i](-1+v)^{-\kappa_y}\right|
 \le 2^\ell C^{h-\ell}.
\end{equation}
To check the last inequality, put \(r=h-\ell\ge s\).
Then \(i\le r-s\).  If \(\kappa_y\ge1\),
\[
 \left|[v^i](-1+v)^{-\kappa_y}\right|
 =\binom{\kappa_y+i-1}{i}\le2^{r-1},
\]
because \(\kappa_y+i-1\le r-1\).  Summing the geometric weights
\(2^i\) gives at most \(4^r\).  If \(\kappa_y=0\), only the
constant coefficient occurs.  This proves \eqref{sine:eq:coefficient-cost}.
The exponent \(h-\ell\), rather than \(h\), will be essential.

\emph{Bounding the Taylor data.}
The polynomial-valued measure with coefficients \(P_y(-1+v)\) is
\[
 \sum_{\substack{j_1,\ldots,j_h\\\mathrm{distinct}}}
     (\mu_{j_1}+v\omega_{j_1})*\cdots*
     (\mu_{j_h}+v\omega_{j_h}).
\]
Choose the \(\ell\) positions at which \(\omega_j\) is used,
and then their distinct rank intervals.  Once those intervals have
been chosen, the remaining \(r=h-\ell\) positions contribute exactly
\(\nu_r(\mathcal B)\), with these \(\ell\) intervals forbidden.
The sum of the norms of all nonnegative \(\omega\)-products is at
most
\[
 \left(\sum_j\norm{\omega_j}_1\right)^\ell\le2^{-\ell}.
\]
Proposition~\ref{sine:prop:conv}, uniformly over the forbidden intervals,
therefore yields
\begin{equation}\label{sine:eq:taylor-data}
 \sum_y|[v^\ell]P_y(-1+v)|
 \le\binom h\ell\,2^{-\ell}(Ca_r)^r,
 \qquad r=h-\ell.
\end{equation}
Multiplying \eqref{sine:eq:coefficient-cost} and \eqref{sine:eq:taylor-data}
cancels \(2^\ell\) against \(2^{-\ell}\).  The triangle inequality,
summed over \(\ell=0,\ldots,d\), gives
\[
 \sum_y|\mathcal L_y(P_y)|
 \le\sum_{r=s}^h\binom hr(Ca_r)^r.
\]
Together with \eqref{sine:eq:recovery-lower} and
\(\binom hr\le(eh/r)^r\), this proves \eqref{sine:eq:master-comparison}.
\end{proof}

\begin{remark}\label{sine:rem:recovery-mechanism}
The lower bound uses only the width of the negative-count support of
each fiber.  It does not require unique signed representations.
The upper bound uses all admissible paths before exceptional paths
are deleted.  Thus the deletion need not preserve any convolution
factorization: its effect is handled solely by
\eqref{sine:eq:functional-norm}.
\end{remark}

\begin{proof}[Proof of Proposition~\ref{sine:prop:comparison}]
Put \(g=h-s\), and let \(\beta_g\) be as in
\eqref{sine:eq:exceptional-mass}.  Lemma~\ref{sine:lem:witness} gives
\[
 \beta_g\le C_0^hK^hp^{h-s}.
\]
Delete the exceptional paths.  Corollary~\ref{sine:cor:trim-fibers}
shows that the remaining polynomials have support diameter at
most \(h-s\).  The original rank intervals have size at most
\(2N/G\) by \eqref{sine:eq:bin-sizes}, so
Proposition~\ref{sine:prop:recovery} applies and yields
\[
 m_0\le(1+9^h)\beta_g+
       \sum_{r=s}^h\left(C_2\frac hr a_r\right)^r.
\]
Finally use Lemma~\ref{sine:lem:path-mass} for the lower bound on
\(m_0\), and substitute the estimate for \(\beta_g\).
All constants are absolute, proving \eqref{sine:eq:comparison}.
\end{proof}

\section{Proof of the main theorem}\label{sine:sec:main-proof}

We now apply Proposition~\ref{sine:prop:comparison}.
The local estimates specify the mass retained and the cost of
exceptional paths; the remaining task is to choose the parameters
so that the two terms on the right of \eqref{sine:eq:comparison}
cannot account for the left-hand side.

\begin{proof}[Proof of Theorem~\ref{sine:thm:main}]
It suffices to prove the result for all sufficiently large \(N\).
Put \(L=\log N\), and suppose that a frequency set \(A\) satisfies
\begin{equation}\label{sine:eq:contradiction}
 M=M(A)\le c_0N^{4/7}L^{-9/7}.
\end{equation}
The constants \(A_0,B_0\) are chosen sufficiently large first,
then \(c_0>0\) sufficiently small, and finally \(N\)
sufficiently large depending on these fixed constants.
Set
\begin{equation}\label{sine:eq:parameters}
 h=\lfloor N^{1/7}L^{3/7}\rfloor,\qquad
 G=\lceil B_0hL\rceil,\qquad
 s=\lceil h/L\rceil,\qquad
 \Lambda=A_0L.
\end{equation}
For large \(N\), we have \(1\le s<h<G\le N/2\).

\smallskip
\noindent\emph{The admissible mass.}
Apply Proposition~\ref{sine:prop:cleaning}.  Since
\[
 \frac{GM\log(2h)}N
 =O\!\left(B_0c_0N^{-2/7}L^{8/7}\right)=o(L^{-1}),
\]
the deleted proportion satisfies
\begin{equation}\label{sine:eq:eta-endpoint}
 \eta\le\frac{A_0^{-1}+o(1)}L.
\end{equation}
By choosing \(A_0,B_0\) large enough, we therefore have
\begin{equation}\label{sine:eq:m0-endpoint}
 (1-\eta-2h/G)^h\ge e^{-s/10}.
\end{equation}
Indeed, \(\log(1-u)\ge-2u\) for sufficiently small positive
\(u\), and \(A_0^{-1}+2B_0^{-1}\) can be made as small as
required.  In particular, \(\eta+2h/G<1\).

\smallskip
\noindent\emph{The exceptional-path term.}
The window and shell bounds can be taken to satisfy
\begin{align}
 K&\le\overline K
   :=C_KA_0B_0c_0^2N^{2/7}L^{-1/7},\label{sine:eq:K-endpoint}\\
 p&\le\overline p
   :=C_pB_0c_0N^{-2/7}L^{1/7},\label{sine:eq:p-endpoint}
\end{align}
where \(C_K,C_p\) are absolute.
For \(K\), use \eqref{sine:eq:K-general}; its maximum with \(1\)
is harmless because \(\overline K\ge1\) for large \(N\).
For \(p\), use Lemma~\ref{sine:lem:shell},
\eqref{sine:eq:bin-sizes}, and \(p=R/n_*\).

Let \(C_0\) be the constant in Proposition~\ref{sine:prop:comparison},
and put
\[
 b_h=C_0^h\overline K^h\overline p^{\,h-s}
       =(C_0\overline K\overline p)^h\overline p^{-s}.
\]
The explicit upper bounds satisfy
\[
 C_0\overline K\overline p\le C'A_0B_0^2c_0^3,
 \qquad
 \log(\overline p^{-s})=\left(\frac27+o(1)\right)h.
\]
The second equality uses \(s=h/L+O(1)\) and \(L=o(h)\).
Using the explicit \(\overline p\) avoids any need for a lower
bound on the actual shell probability.

Fix \(J>\log9+2\).  Once \(A_0,B_0,J\) are fixed, choosing
\(c_0\) sufficiently small gives
\begin{equation}\label{sine:eq:beta-endpoint}
 b_h\le e^{-Jh}
\end{equation}
for all sufficiently large \(N\).
Thus the first term on the right of \eqref{sine:eq:comparison}
is at most
\[
 (1+9^h)b_h\le2e^{-2h}.
\]

\smallskip
\noindent\emph{The cancellation term.}
For \(s\le r\le h\), one has \(h/r\le L\), and
\[
 \frac{M}{\sqrt{Nh}}\le2c_0L^{-3/2}.
\]
Consequently
\begin{align}
 \frac hr a_r
 &=\frac{M}{\sqrt{Nh}}\left(\frac hr\right)^{3/2}
   +\left(\eta+\frac{2h}{G}\right)\frac hr
   +\sqrt{\frac hG}\sqrt{\frac hr}\notag\\
 &\le2c_0+A_0^{-1}+2B_0^{-1}+B_0^{-1/2}+o(1).
 \label{sine:eq:ar-endpoint}
\end{align}
The constant \(C_2\) in \eqref{sine:eq:comparison} is independent
of \(A_0,B_0,c_0\).  The choices of \(A_0,B_0\) and then
\(c_0\) can therefore satisfy all the preceding requirements
and also give
\[
 C_2\frac hr a_r\le\frac14\qquad(s\le r\le h)
\]
for large \(N\).  The second term on the right of
\eqref{sine:eq:comparison} is at most \(2\cdot4^{-s}\).

Proposition~\ref{sine:prop:comparison} would now imply
\[
 e^{-s/10}\le2e^{-2h}+2\cdot4^{-s}.
\]
This is impossible as \(s\to\infty\), since \(h\ge s\).
Thus, for every sufficiently large \(N\), no set \(A\)
satisfies \eqref{sine:eq:contradiction}, proving the desired
uniform bound in that range.
For the finitely many remaining \(N\), use
\(M(A)\ge\sqrt{N/2}\) and decrease the final absolute constant.
Replacing \(\log N\) by \(\log(2N)\) gives
\eqref{sine:eq:main} for every \(N\ge1\).
\end{proof}

\subsection{The logarithmic endpoint}\label{sine:subsec:exponent}

The power constraints in Section~\ref{sine:sec:setup} meet at
\(\delta=1/14\) and \(\alpha=1/7\).
To see the logarithmic balance, write
\[
 h=N^{1/7}L^b,\qquad M=c_0N^{4/7}L^a,\qquad
 G\asymp hL,\qquad s\asymp h/L,\qquad\Lambda\asymp L.
\]
The first term of \((h/r)a_r\), maximized over \(r\ge s\),
requires \(a-b/2+3/2\le0\).
The counting product \(Kp\) requires \(3a+2b+3\le0\).
Their common boundary is
\[
 b=\frac37,\qquad a=-\frac97.
\]
These are the powers used in \eqref{sine:eq:parameters} and
\eqref{sine:eq:contradiction}.  Improving the power within this
argument would require an improvement in at least one of
its two underlying constraints.

\end{document}